\documentclass[11pt,reqno]{amsart}
\usepackage[letterpaper,left=1.15in,right=1.15in,top=1.05in,bottom=1.08in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,xcolor}
\definecolor{ink}{RGB}{27,65,102}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdfauthor={Contributed by Keiho Matsumoto},
  pdftitle={Finiteness of Fourier-Mukai partners of hyperk\"ahler varieties},
  bookmarksopen=true,bookmarksopenlevel=0]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\C}{\mathbf C}
\newcommand{\R}{\mathbf R}
\newcommand{\Db}{\mathrm D^{\mathrm b}}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\g}{\mathfrak g}
\newcommand{\cP}{\mathcal P}
\newcommand{\FM}{Fourier--Mukai}
\newcommand{\HK}{hyperk\"ahler}
\newcommand{\BB}{Beauville--Bogomolov}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\ch}{ch}
\DeclareMathOperator{\td}{td}
\DeclareMathOperator{\tr}{tr}
\title[Fourier--Mukai partners of hyperk\"ahler varieties]{Finiteness of Fourier--Mukai partners\\
of hyperk\"ahler varieties}
\author[Contributed by Keiho Matsumoto]{%
  \NoCaseChange{\normalsize Contributed by Keiho Matsumoto}}
\date{December 30, 2026}

\thanks{\textit{Contributor's note.} Keiho Matsumoto posed the problem,
which was one of the goals of his JSPS postdoctoral fellowship proposal
(JSPS KAKENHI Grant Number JP25KJ0210). OpenAI's ChatGPT (Astra~6.3)
devised the proof. ChatGPT wrote and revised the mathematical text.
Matsumoto supplied neither the strategy nor any of the mathematical
ideas of the proof and took no part in writing it.}
\begin{document}
\begin{abstract}
We prove that every complex projective irreducible holomorphic
symplectic manifold has only finitely many Fourier--Mukai partners up
to isomorphism. We impose no condition on their deformation types.
We transport their cohomological grading operators to a single
Looijenga--Lunts--Verbitsky Lie algebra. A theorem of Borel and
Harish-Chandra gives finitely many arithmetic orbits. Each orbit
determines the integral Hodge structure in degree two together with
its Beauville--Bogomolov form and the Fujiki constant.
\end{abstract}
\maketitle

\section{Introduction}

We work over $\C$. A \HK{} variety is a projective irreducible
holomorphic symplectic manifold. Smooth projective varieties are
\FM{} partners if their bounded derived categories of coherent
sheaves are equivalent as $\C$-linear triangulated categories.

\begin{theorem}\label{main}
Every \HK{} variety has only finitely many \FM{} partners up to
isomorphism.
\end{theorem}

Bridgeland and Maciocia proved this for K3 surfaces
\cite[Prop.~5.3]{BM}. Beckmann \cite[Thm.~9.4]{Beck} proved
finiteness when both varieties are of $\mathrm{K3}^{[n]}$ type,
and Yang \cite[Thm.~7.1.4]{Yang} did so when both are of generalized
Kummer type. Piroddi and R\'ios Ortiz \cite[Prop.~2.11 and
Cor.~2.12]{PR} studied the related problem of fixing the ambient
lattice and the transcendental Hodge lattice.

Fix a \HK{} variety $X$ of dimension $2n$. Any partner $Y$ is
again \HK{} \cite[Thm.~0.4]{HN}, of dimension $2n$ by comparison
of Serre functors. The cohomological transform $F_Y$ of an equivalence
$\Db(Y)\simeq\Db(X)$ can mix degrees. Taelman
\cite[proof of Thm.~5.3]{Tae} corrects the grading over $\Q$.
Here we need to control the integral lattices as well.

Let $\theta_Y$ act by $i-2n$ on $H^i(Y,\Q)$. We study the pair
\[
       \bigl(F_Y L_Y,\,F_Y\theta_YF_Y^{-1}\bigr),
       \qquad L_Y=H^{\mathrm{ev}}(Y,\Z)/\mathrm{torsion},
\]
on the even rational cohomology of $X$. Uniform bounds on the
denominators give finitely many lattices. For each lattice we compare
the gradings under its Hodge automorphisms that normalize the
Looijenga--Lunts--Verbitsky (LLV) algebra. The grading singles out
cup product by degree-two classes inside this algebra
(Proposition~\ref{pr:graded}).

\section{The group acting on the gradings}\label{sec:orbits}

\subsection{Integral points on adjoint orbits}
A lattice in a rational vector space is a free abelian subgroup
whose basis is a rational basis of that space.

\begin{lem}\label{le:orbits}
Let $G\subset\GL(V)$ be a connected reductive group over $\Q$,
let $L\subset V$ be a lattice, and put $\Gamma=G(\Q)\cap\GL(L)$.
For any finite $S\subset\C$, the elements of
$\Lie(G)(\Q)\cap\End_{\Z}(L)$ that are diagonalizable on $V_\C$
with eigenvalues in $S$ form a finite union of $\Gamma$-conjugacy
classes.
\end{lem}
\begin{proof}
Fix a maximal torus $T$ of $G_\C$. Every such element is
$G(\C)$-conjugate to an $x\in\Lie(T)$. For each weight $\chi$ of
$T$ on $V_\C$ we have $d\chi(x)\in S$. Faithfulness implies that
these differentials span $\Lie(T)^*$, so only finitely many $x$
are possible.

Each of these complex adjoint orbits is closed, since
$\operatorname{ad}(x)$ is semisimple \cite[Prop.~10.1(a)]{BHC}.
In a basis of $L$ the group $\Gamma$ is the group of integral
points of $G$. It preserves the full lattice
$\Lie(G)(\Q)\cap\End_{\Z}(L)$ under conjugation. The theorem of
Borel and Harish-Chandra \cite[Thm.~6.9]{BHC}, applied to the
adjoint representation, gives finitely many $\Gamma$-orbits in
the intersection of each closed orbit with this lattice.
\end{proof}

\subsection{The Hodge centralizer}
For a \HK{} variety $W$ of dimension $2n$, set
\[
 V_W=\bigoplus_{j=0}^{2n}H^{2j}(W,\Q)(j),\qquad
 L_W=\bigoplus_{j=0}^{2n}H^{2j}(W,\Z)_{\fr}(j).
\]
Here $\fr$ means quotient by torsion. The Tate twists make $V_W$
a polarizable Hodge structure of weight zero. We suppress the Tate
generators when working with the underlying vector space or lattice.
Let $q_W$ be the primitive integral \BB{} bilinear form, positive
on K\"ahler classes. We write $q_W(a)=q_W(a,a)$ and normalize
the Fujiki constant $c_W>0$ by
\begin{equation}\label{fujiki}
                  \int_W a^{2n}=c_W q_W(a)^n
                  \qquad (a\in H^2(W,\R)).
\end{equation}

The LLV Lie algebra $\g_W$ is generated on rational cohomology by
the Lefschetz triples of
degree-two Lefschetz classes. It contains $\theta_W$. Write $e_a$
for cup product with $a$. The graded description of the LLV algebra
\cite[Thm.~3.1]{Tae} gives
\begin{equation}\label{llv}
 \g_W\simeq\mathfrak{so}\bigl((H^2(W,\Q),q_W)\oplus U\bigr),
 \qquad
 (\g_W)_2:=\{x\in\g_W:[\theta_W,x]=2x\}
       =\{e_a:a\in H^2(W,\Q)\},
\end{equation}
where $U$ is a hyperbolic plane. Since $b_2(W)+2\geq5$, the Lie
algebra is absolutely simple. Its action on $V_W$ is faithful,
as it is nonzero by $e_a(1)=a$. We identify $\g_W$ with its image
in $\End_\Q(V_W)$. Let $S_W\subset\GL(V_W)$ be the image of the
spin group integrating this action \cite[\S3.1 and Lem.~5.1]{Tae}.
It is connected and semisimple with Lie algebra $\g_W$.

\begin{lem}\label{le:cen}
There is a connected reductive $\Q$-subgroup $G_W\subset S_W$
with
\[
      \Lie(G_W)(\Q)=\g_W\cap\End_{\mathrm{HS}}(V_W).
\]
Its rational points preserve the Hodge structure and normalize
$\g_W$.
\end{lem}
\begin{proof}
Let $M_W$ be the Mumford--Tate group of $V_W$. The Hodge circle
acts on $H^{p,q}(W)$ by $z^{p-q}$ for $|z|=1$. Its infinitesimal
generator is $\sqrt{-1}(h_p-h_q)$, where on $H^{p,q}(W)$ the
operators $h_p,h_q$ act by $p-n,q-n$, respectively. Both operators
belong to $\g_{W,\C}$ by \cite[Cor.~2.12]{Tae}. Thus the generator
belongs to $\g_{W,\R}$ and the circle lies in $S_W(\R)$. As the
weight is zero, $M_W$ is the smallest $\Q$-algebraic subgroup
of $\GL(V_W)$ containing this circle. Hence $M_W\subset S_W$.

Take $G_W=Z_{S_W}(M_W)^\circ$. Its Lie algebra consists of the
$M_W$-fixed elements of $\g_W$. This gives the equality since
$\End_{M_W}(V_W)=\End_{\mathrm{HS}}(V_W)$.
Each element of $G_W(\Q)$ commutes with $M_W$ and belongs to
$S_W$, so it preserves the Hodge structure and normalizes $\g_W$.

For completeness, we check reductivity over $\C$. The trace pairing
$(x,y)\mapsto\tr_{V_W}(xy)$ on $\g_W$ is invariant and nondegenerate
by simplicity and $\tr_{V_W}(\theta_W^2)>0$. Since $V_W$ is polarizable,
$M_W$ is reductive. Its fixed subspace in $\g_W$ is orthogonal to
every nontrivial simple $M_W$-summand. Hence the restricted pairing
on $\Lie(G_W)$ is nondegenerate. On each simple quotient of a
$G_W$-composition series of $V_{W,\C}$, the unipotent radical acts
trivially, since its fixed vectors form a nonzero $G_W$-submodule.
Its Lie algebra therefore acts by strictly block triangular matrices
and pairs to zero with $\Lie(G_W)$. Nondegeneracy forces this Lie
algebra to vanish.
\end{proof}

\section{Recovering cup product by degree-two classes}\label{sec:grading}

Fix a \HK{} variety $X$ of dimension $2n$ and a positive integer $N$.
Consider the \HK{} varieties $Y$ of dimension $2n$ admitting a
rational Hodge isomorphism $F_Y\colon V_Y\to V_X$ such that
\begin{equation}\label{bounded}
 F_Y\g_YF_Y^{-1}=\g_X,\qquad
 N L_X\subset F_YL_Y\subset N^{-1}L_X .
\end{equation}
We allow $F_Y$ to mix the degrees of even cohomology.

\begin{prop}\label{pr:graded}
The varieties satisfying \eqref{bounded} can be partitioned into
finitely many classes such that for any $Y,Z$ in the same class
there is an isomorphism of graded integral Hodge structures
\[
 u\colon H^{\mathrm{ev}}(Y,\Z)_{\fr}\xrightarrow{\ \sim\ }
               H^{\mathrm{ev}}(Z,\Z)_{\fr}
\]
with $u(1)=1$ and
\begin{equation}\label{product}
 u(a\smile x)=u(a)\smile u(x)
 \qquad (a\in H^2(Y,\Z),\ x\in H^{\mathrm{ev}}(Y,\Z)_{\fr}).
\end{equation}
Moreover, $u$ induces an integral Hodge isometry in degree two
for the \BB{} forms, and $c_Y=c_Z$.
\end{prop}

\begin{proof}
Choose one $F_Y$ for each $Y$. The image lattices $F_YL_Y$ form
a finite set because $N^{-1}L_X/NL_X$ is finite. Fix one such
lattice $L'$ and restrict to those $Y$ for which $F_YL_Y=L'$.
The transported grading
\[
                         s_Y=F_Y\theta_Y F_Y^{-1}
\]
lies in $\g_X$ by \eqref{bounded}. It preserves $L'$ and is a
Hodge endomorphism of $V_X$. Lemma~\ref{le:cen} therefore gives
\[
 s_Y\in\Lie(G_X)(\Q)\cap\End_{\Z}(L'),\qquad
 \operatorname{Spec}(s_Y)\subset\{-2n,-2n+2,\ldots,2n\}.
\]
Each $s_Y$ is diagonalizable. By Lemma~\ref{le:orbits} there are
only finitely many conjugacy classes under
$\Gamma_{L'}=G_X(\Q)\cap\GL(L')$. Partition the varieties by $L'$
and by the $\Gamma_{L'}$-orbit of $s_Y$.

For $Y,Z$ in the same class choose $\gamma\in\Gamma_{L'}$
with $\gamma s_Y\gamma^{-1}=s_Z$. Then
\[
             u=F_Z^{-1}\gamma F_Y,\qquad u\theta_Y=\theta_Zu .
\]
Since $\gamma L'=L'$, we have $uL_Y=L_Z$. The intertwining relation identifies the summands of each
degree, so we can undo their Tate twists. We obtain an isomorphism
of graded integral Hodge structures. Its degree-zero part is a sign.
Replacing $u$ by $-u$ if necessary, we arrange that $u(1)=1$.
This leaves conjugation by $u$ unchanged.

By Lemma~\ref{le:cen} and \eqref{bounded}, we have
$u\g_Yu^{-1}=\g_Z$. Conjugation by $u$ identifies the degree-two
parts in \eqref{llv}. Thus for each $a\in H^2(Y,\Q)$ there is a
$b\in H^2(Z,\Q)$ with
\[
              u e_a u^{-1}=e_b,\qquad
              b=e_b(1)=u e_a(1)=u(a).
\]
This proves \eqref{product} over $\Q$ and hence on the free
integral lattices. The groups $H^2(Y,\Z)$ and $H^2(Z,\Z)$ are
torsion-free by simple connectivity and the universal coefficient
theorem.

The map in top degree is multiplication by a sign $\varepsilon$
in the bases given by the classes of points. Applying
\eqref{product} repeatedly and using \eqref{fujiki}, we get
\[
 c_Z q_Z(u(a))^n
    =\int_Z u(a)^{2n}
    =\varepsilon\int_Y a^{2n}
    =\varepsilon c_Y q_Y(a)^n
       \qquad (a\in H^2(Y,\R)).
\]
Take $a=\sigma+\bar\sigma$ for a nonzero holomorphic two-form
$\sigma$ on $Y$. Both quadratic forms are positive there, since
$u$ is a Hodge isomorphism. Thus $\varepsilon=1$. Taking positive
$n$-th roots on a neighborhood of this $a$ gives
$q_Z\circ u=(c_Y/c_Z)^{1/n}q_Y$ there and hence everywhere by
polynomiality. Polarization gives the same proportionality for
the bilinear forms. Both are primitive on the same integral lattice,
so the positive scalar is one. This proves $q_Z\circ u=q_Y$ and
$c_Z=c_Y$.
\end{proof}

\begin{lem}\label{le:transform}
There is a positive integer $N$ depending only on $n$ such that
every \FM{} partner of $X$ admits a map satisfying \eqref{bounded}.
\end{lem}
\begin{proof}
Let $\cP\in\Db(Y\times X)$ be the kernel of an equivalence
$\Db(Y)\simeq\Db(X)$, which exists by Orlov's representability
theorem \cite[Thm.~2.2]{Or}. With $p_Y,p_X$ the projections, put
\[
 F_Y(x)=p_{X*}\bigl(p_Y^*x\smile\ch(\cP)\smile
                           \sqrt{\td(Y\times X)}\bigr).
\]
The component of codimension $2n+j$ of the Mukai vector shifts
bidegrees by $(j,j)$, which the Tate twists cancel. The inverse
equivalence induces the inverse transform by Grothendieck--Riemann--Roch.
Thus $F_Y$ is an isomorphism of rational Hodge structures from
$V_Y$ to $V_X$. Taelman's equivariance theorem \cite[Thm.~A]{Tae}
identifies the LLV algebras by conjugation on total cohomology.
Their actions remain faithful on even cohomology, giving the first
condition of \eqref{bounded}.

Through codimension $4n$, the Mukai vector is a universal polynomial
in integral Chern classes with rational coefficients. Choose $N$
clearing its denominators. Pullback, cup product and proper
pushforward preserve integral cohomology modulo torsion, so
$NF_YL_Y\subset L_X$. Applying the same bound to the inverse
kernel gives $NF_Y^{-1}L_X\subset L_Y$, as required.
\end{proof}

\section{From the grading to the variety}\label{sec:geometry}

\begin{lem}\label{le:periods}
In fixed dimension, finitely many integral Hodge isometry classes
of $(H^2,q)$ and finitely many Fujiki constants give only finitely
many birational classes of \HK{} varieties.
\end{lem}
\begin{proof}
The discriminants of the \BB{} lattices take finitely many
values. By the finiteness theorem of Huybrechts and Kamenova
\cite[Thm.~4.4]{Kam}, recalled in \cite[Thm.~1.5]{FLTZ}, there are
only finitely many deformation types.

Fix one such type. By differentiable local triviality we can
identify the underlying differentiable manifolds with one manifold
$M$ with degree-two lattice $(\Lambda,q)$. Fix the orientation
of $M$ and the orientation of the positive three-planes, allowing
for the finitely many choices. A given Hodge isometry class
determines a single $\mathrm O(\Lambda,q)$-orbit of period lines
before imposing the orientation conditions. The image of the
mapping class group preserving the chosen orientations has finite
index in $\mathrm O(\Lambda,q)$ \cite[\S3, before Thm.~3.1]{Loo}.
Thus, up to diffeomorphisms, only finitely many period lines occur.

Each line determines the full Hodge structure in degree two,
since $H^{1,1}$ is the orthogonal complement of the line and its
conjugate. Looijenga's weak global Torelli theorem
\cite[Cor.~3.3]{Loo} gives only finitely many bimeromorphic
classes for each of these Hodge structures on $M$. Since the varieties
are projective, bimeromorphic maps between them are birational.
\end{proof}

\newpage
\begin{lem}\label{le:models}
Each birational class of \HK{} varieties contains only finitely
many isomorphism classes.
\end{lem}
\begin{proof}
Fix a member $W$. If $b_2(W)\geq5$, this is
\cite[Thm.~2.13]{FLTZ}. Suppose $b_2(W)\leq4$. Every birational
map $W\dashrightarrow W'$ to another member is an isomorphism in
codimension one, since both varieties are terminal minimal models
\cite[proof of Thm.~1]{Kaw}.

If $\rho(W)=1$, the strict transform on $W$ of a very ample divisor
on $W'$ is ample. Indeed, it is an effective nonzero divisor and
hence lies on the ample ray. The two divisors have isomorphic
section rings by normality and the codimension-one isomorphism.
Taking $\operatorname{Proj}$ gives $W\simeq W'$.

Since $1\leq\rho(W)\leq b_2(W)-2$, only $b_2(W)=4$ and $\rho(W)=2$
remain. Every nef line bundle on $W$ is semiample by Engel and Mauri
\cite[Thm.~1.1]{EM}. Apply H\"oring, Pacienza and Xie
\cite[Thm.~1.4(b)]{HPX} to $W\to\operatorname{Spec}\C$. The total
space is smooth, hence $\Q$-factorial and klt, and its only fiber
is $W$. Their theorem gives finitely many small $\Q$-factorial
modifications of $W$ up to isomorphism. Every $W'$ above is such
a modification.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For fixed $X$ and $N$, Proposition~\ref{pr:graded} gives finitely
many integral Hodge isometry classes in degree two and finitely many
Fujiki constants for the varieties satisfying \eqref{bounded}.
Lemma~\ref{le:periods} gives finitely many birational classes, and
Lemma~\ref{le:models} gives finitely many isomorphism classes in each.
By Lemma~\ref{le:transform}, a single $N$ works for all \FM{} partners
of $X$.
\end{proof}

\microtypesetup{expansion=false}

\end{document}